\documentclass[10pt,a4paper]{article}
\usepackage[left=23mm,right=23mm,top=22mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\usepackage{newtxtext,newtxmath}
\usepackage{titlesec}
\definecolor{ink}{HTML}{105559}
\definecolor{soft}{HTML}{45666B}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Numerical Bounds for the Limiting Value of Robbins' Problem: Bounded Scores and Nonasymptotic Inference},pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{1.65ex plus .6ex}{.6ex}
\titlespacing*{\subsection}{0pt}{1.5ex plus .4ex}{.5ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\begin{document}
{\noindent\small\color{soft} OPTIMAL STOPPING \enspace / \enspace RESEARCH PREPRINT \hfill Revision 2 \quad 16 December 2026\par}
\vspace{.7em}
{\noindent\LARGE\bfseries Numerical Bounds for the Limiting Value of Robbins' Problem: Bounded Scores and Nonasymptotic Inference\par}
\vspace{.6em}
{\noindent\color{ink} Wentao Meng, contributor \hfill \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}\par}
{\noindent\color{ink}\rule{\linewidth}{.7pt}\par}
\begin{abstract}
In Robbins' full-information stopping problem, the objective is to minimize the expected rank of an observation selected without recall. We estimate the limiting optimal expected rank directly in the Poisson model. A stopped dual martingale and a relaxation of the remaining problem give a bounded lower score. A feasible rule with a fallback policy gives a bounded upper score. The two means bracket the optimum even when the learned value predictor is inaccurate. Inverting predictable betting tests on 10,240,000 lower and 40,960,000 upper observations gives the interval $[2.305939,2.306646]$. Under the stated sampling and implementation assumptions, the fixed-design procedure has coverage at least 99.98\%, with a simultaneous guarantee of at least 99.94\% across three formal runs. We provide a rational check of both tests from compressed integer moments and report a sensitivity analysis for random streams previously used in software tests.
\end{abstract}

\section{The target and the change in inference}
Observe $n$ independent uniforms on $[0,1]$ in sequence. At each observation either accept it and stop, or reject it irrevocably. The last observation must be taken if reached. With rank one assigned to the minimum, put
\[
 v_n=\inf_{\tau}\E\left[1+\sum_{i\ne\tau}\ind_{\{X_i<X_\tau\}}\right],
 \qquad v=\lim_{n\to\infty}v_n ,
\]
where $\tau$ ranges over stopping times for the entire observed history. We use convergence from Bruss and Ferguson \cite{bf} and the identification of $v$ with the full-information Poisson value in Gnedin \cite[Section~4]{gnedin}, for linear rank loss. We correct a historical comparison in version~1 \cite{v1}. The authors of \cite{bf} describe the limiting column of their Table~3 as extrapolated. In particular, we withdraw the use of $1.908$ as a proved lower bound.

Our approach builds on dual bounds for optimal stopping \cite{rogers} and the additive history costs and policy improvement studied for this problem by Mazzella \cite{mazzella}. Mazzella reports a finite-horizon dual lower confidence bound of $2.2731$ and a policy upper confidence bound of $2.3088$ at individual error levels $10^{-3}$. Here both scores target the limiting model directly. The lower score allows the observer to use future information after subtracting a martingale. The upper score evaluates a feasible policy after subtracting another stopped martingale. The predictor affects the separation and variability of the scores. The direction of each expectation inequality is proved independently of prediction accuracy.

\begin{center}
\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Study & Inference & Lower end & Upper end & Width\\
\midrule
Version 1 & Batch $t$, nominal & 2.300800 & 2.307100 & 0.006300\\
A & Empirical Bernstein & 2.303903 & 2.309866 & 0.005963\\
B & Betting, full range & 2.304896 & 2.306913 & 0.002017\\
C & Betting, one-sided caps & 2.305939 & 2.306646 & 0.000707\\
\bottomrule
\end{tabular}
\end{center}

Version~1 used 40 batch means on each side and a Student reference distribution. Its joint $99.98\%$ level was nominal. We withdraw any finite-sample interpretation of that level. The last three rows are separate formal experiments with bounded observations. The final width is about one ninth of the first. Comparisons of widths across rows reflect changes in estimators as well as confidence procedures. We give the full construction and replication materials for C. The original control-variate policy iteration, the separate Meier--S\"ogner comparison and their associated diagnostics remain in \cite{v1} and play no role in the new interval.
\section{From predictable controls to bounded observations}\label{sec:r1scores}

We describe the experiment used for run C. All statements about expectations and supports in this section concern the ideal algorithm with independent continuous random inputs and exact arithmetic. A trained function is held fixed when taking each expectation.

\subsection{Poisson coordinates and a fallback policy}

On the unit-intensity Poisson strip $[0,1)\times[0,\infty)$, let $(t,x)$ denote time and height. A rule selects one arrival almost surely, using only observations to date. Lower height is better. Set
\[
 u=-\log(1-t),\qquad y=(1-t)x .
\]
The Jacobian has determinant one, so arrivals in $(u,y)$ have intensity $du\,dy$. At time $u$ the scaled height of a past point is $z=e^{-u}x$. Write $c_{u-}$ for this multiset just before an arrival, $c_u$ for the updated multiset, and $N_c(y)$ for the number of its elements strictly below $y$. The conditional expected rank of a selection at $(u,y)$ is
\[
 L(c_{u-},y)=1+N_{c_{u-}}(y)+y,
\]
since the future rectangle of smaller heights has area $y$. Write $V(c)$ for the infimum of expected rank when we start with history $c$ and a fresh strip in the scaled coordinates. The target is $v=V(\varnothing)$.

For $b>1$ consider the first subsequent point with $y\le b$. Its waiting time $W$ and scaled height $Y$ are independent, with laws $\operatorname{Exp}(b)$ (rate $b$) and $\operatorname{Unif}[0,b]$. A point now at $z$ contributes to its rank with probability
\[
 k_b(z)=\mathbb P(Y>ze^{-W})=
 \begin{cases}1-z/(b+1),&z\le b,\\
 (b/z)^b/(b+1),&z>b.
 \end{cases}
\]
Earlier rejections during the wait lie above $b$ in their arrival coordinates. Their expected contribution is
\[
 \int_0^\infty e^{-bs}\,\mathbb E[(e^sY-b)_+]\,ds
 =\frac b2\int_0^\infty e^{-bs}(e^s-2+e^{-s})\,ds
 =\frac1{b^2-1},
\]
by conditioning on $W,Y$ and integrating over the lag $s$ before selection. Thus the cost with empty history is $1+b/2+1/(b^2-1)$. We use $b=2$, write $A=7/3$, and retain the linear history contribution.

\paragraph{What is observed.}
The simulation generates only points with original height $x<X$, where $X=800$, up to log time $T=5$. In original time these have rate $X$ and independent uniform marks on $[0,X)$. Let $\mathcal G_u$ be their filtration and put $H(u)=Xe^{-u}$. At any bounded $\mathcal G$-stopping time $u$, conditional on the observed history, the past outside this window is a Poisson process of scaled heights with intensity $(e^u-1)\,dz$ above $H(u)$. Indeed, the entire outside process is independent of the inside process, and the original time elapsed is $1-e^{-u}$. Hence at a switch to the fallback rule its conditional expected cost is $A+S(u)$, where
\begin{equation}\label{eq:r1S}
 S(u)=\sum_{x_i<X,\,u_i\le u}k_2(e^{-u}x_i)
        +(e^u-1)\int_{H(u)}^\infty k_2(z)\,dz .
\end{equation}
For an inside selection $L$ is observable exactly, since no outside point can improve on its height.

\subsection{A fixed predictor and a compensated sum}

For a time step $[a,d)$ let $m=(a+d)/2$. Project only the \emph{step-start} inside history to heights $x_i e^{-m}$, and add the deterministic outside intensity at time $m$ when computing sums of features. Denote the resulting version of \eqref{eq:r1S} by $S_m^a$. In particular, arrivals in $(a,m]$ are unavailable to the predictor. Starting at $a=0$, choose the step length by the range containing $a$, truncate at $T$, and repeat from $d$. The upper run uses lengths
\[
 \begin{array}{c|cccc}
 a &[0,1.5)&[1.5,2.5)&[2.5,3.5)&[3.5,5)\\ \hline
 d-a\ \text{before truncation}&0.005&0.010&0.020&0.040
 \end{array}
\]
and the lower run multiplies these by $1/8$.

\paragraph{Learning and evaluation.}
A larger scalar network was fitted using a Bellman residual and control-variate estimates of policy values. A smaller network was trained to reproduce the correction to the fallback value and the effect of inserting one point at each of 24 knots. Only the frozen smaller network is needed to simulate the scores. Its 60 inputs use 36 history sums (eight $k_b$ kernels and the squared and cubed positive parts of $1-z/c$ at 14 cutoffs $c$), and $e^{-z},e^{-5z/2}$ for each of the 12 lowest inside heights, padded with zeros. The first sum enters as $\log(1+S_m^a)$. For any other kernel $f$ with sum $S_f$, the input is
\[
 \frac{S_f-\frac12 S_m^a\int_0^\infty f(z)\,dz}{\sqrt{1+S_m^a}} .
\]
After fixed standardization, the shared hidden layers have widths 64 and 48. The two branches have hidden widths 32 and 48. The hidden activation $r/\sqrt{1+r^2}$ gives a uniform bound on the scalar correction in
\[
 \widehat V=A+S_m^a+\Delta,\qquad
 |\Delta|\le D=|b_{\rm out}|+\|w_{\rm out}\|_1<1.811633 ,
\]
where the last inequality uses the frozen scalar output weights. The second branch adds corrections to $k_2$ at the knots. Clip to $[0,1]$, set the value at zero to one, and replace each remaining entry by the maximum from that entry to the last. Interpolate linearly up to the last knot at 16 and extend by $h(16)k_2(y)/k_2(16)$. This gives a nonincreasing function $0\le h\le1$. The argument below needs no accuracy claim for either branch.

\paragraph{Compensation.}
Write $R=2^{30}$ and let $N_a^m(y)$ count the projected inside points below $y$. On $[a,d)$ define
\[
 g_a(y)=\mathbf 1_{\{y<H(d)\}}
 \min\{1+\min(N_a^m(y),R)+y-\widehat V,\ h(y)\},\qquad
 G_a=\int_0^{H(d)}g_a(y)\,dy.
\]
The cutoff $H(d)$ is within the simulated window throughout the step. The upper implementation omits the count cap in the jump. This gives the same jump before switching, since active steps start at $S(a)<100$ and each observed point contributes at least $k_2(800)=1/480000$ to $S(a)$. The present step's arrivals are excluded from $N_a^m$ even after they have entered the actual history.

Starting from $M_0=0$, add $g_a(y)$ at arrivals and use slope $-G_a$ between arrivals. This is a square-integrable martingale also in the full Poisson filtration. Indeed the integrand is fixed at the step start, the compensation follows from independent increments, and its absolute value on a bounded region is bounded by a constant times one plus the total inside count to time $T$, which has finite second moment. There is no discretization bias in this martingale identity. The step size changes the control itself.

For clarity, if $q$ is where the increasing first branch crosses $h$ (use the interval endpoints for an empty branch), and $z_j$ are the ordered projected inside heights, then
\[
 G_a=(1-\widehat V)q+\tfrac12 q^2+
 \sum_{j\le \min(R,n_a)}(q-z_j)_+
 +\int_q^{H(d)} h(y)\,dy ,
\]
where $n_a$ is the step-start inside count. The last integral uses trapezoids on linear pieces and the integral of a multiple of $y^{-2}$ beyond 16. Crossings at jumps use the jump location. The implementation uses a linear solve on linear pieces and 55 bisections when a root in the tail is needed. The mathematical identity uses the true crossing. Finite precision in locating it and in evaluating the compensator remains an implementation assumption.

\subsection{The lower observation and its terminal relaxation}

Let $\sigma$ be the first time $M$ reaches or exceeds 160, truncated at $T$. We first describe the terminal cost $W_\sigma$. Conditional on the full past at $\sigma$, keep a finite list $z_1\le\cdots\le z_n$ of the current scaled heights. Put $r=\min(n,R)$. Discard the other points and use only these first $r$ points in future rank counts. The resulting relaxation is evaluated on a deterministic grid $0=s_0<\cdots<s_J$ of times elapsed since $\sigma$. Initialize
\[
 w_J=\max\{1,(1+r)(1-z_r e^{-s_J})\}
\]
for $r>0$, and use $w_J=1$ otherwise. For $j=J-1,\ldots,0$, let $h_j=s_{j+1}-s_j$ and compute
\begin{equation}\label{eq:r1relax}
 w_j=\mathbb E\min\left\{w_{j+1},\
 1+Y_j+\sum_{i=1}^r\mathbf 1_{\{z_i e^{-s_j}<Y_j\}}\right\},
 \qquad Y_j\sim\operatorname{Exp}(h_j).
\end{equation}
These one-dimensional expectations are evaluated by splitting at the ordered heights and the truncation level and integrating affine functions against the exponential density.

\begin{lemma}\label{lem:r1relax}
For every such list and grid, $w_0\le V(c_\sigma)$.
\end{lemma}
\begin{proof}
At $s_J$ the expected number of future points beating the retained point at $z_r$ is $z_r e^{-s_J}$. With probability at least $1-z_r e^{-s_J}$ none beats it, so every future choice on that event has rank at least $1+r$. Rank is also at least one. This proves the terminal bound conditional on reaching that time.

Within a grid interval the least arriving scaled height has survival function $\exp(-h_j y)$. If a rule selects in that interval, the conditional rank cost $L$ at its selected point is pathwise at least the second entry in the minimum in \eqref{eq:r1relax}. The selected height is at least the minimum, the old heights have further decayed, and all additional past points can only increase the count. This comparison uses the random variable $L$ itself, whose expectation on selection in the interval equals the corresponding expected rank contribution. If the rule continues, conditional on the history at the next endpoint its remaining expected rank is at least $w_{j+1}$ by induction. Taking the smaller cost for each interval realization and averaging proves the recursion as a lower bound. Independent future increments justify the same argument after the bounded stopping time $\sigma$.
\end{proof}

The first list contains only inside heights. The second adds the outside history up to $\max\{H(\sigma),40\}$ and the last adds the remaining heights up to 1000. Generate these disjoint bands by their conditional Poisson law described above. Equivalently, reveal the actual outside history on demand. Use the maximum $W_\sigma$ of the four bounds obtained on the following grids, with the last two rows using the last list. Each row specifies right endpoints and nominal mesh lengths. Use the nearest integer (ties to even) to length divided by mesh for the number of equal subdivisions in each interval.
\[
 \begin{array}{c|l|l}
 &\text{right endpoints}&\text{nominal mesh lengths}\\\hline
 0&0.5,1.5,3,6&0.05,0.15,0.30,0.75\\
 1&0.5,1.5,3,6,9&0.01,0.025,0.06,0.15,0.50\\
 2&0.5,1.5,3,6,10&0.002,0.005,0.02,0.08,0.25\\
 3&0.5,1.5,3,6,11&0.0002,0.0008,0.004,0.025,0.15
 \end{array}
\]
The maximum is valid even for grids that are not nested. Evaluation may stop once the running maximum minus $M_\sigma$ is at least the best arrival bound below.

\paragraph{All arrivals up to and including the cutoff.}
Let $I$ be the minimum of two types of candidates. At every inside arrival up to and including $\sigma$ use $1+\min(N_{c_{u-}}(y),R)+y-M_u$, with $M_u$ taken \emph{after} the jump. For each step visited, also use
\[
 1+\min(n_a,R)+H(d)-\sup_{a\le u\le d\wedge\sigma} M_u .
\]
The supremum includes the limiting values just before jumps. Every outside arrival in that step has all $n_a$ inside points below it and scaled height at least $H(d)$. Thus $I$ bounds from below the adjusted cost at every possible arrival up to $\sigma$. Define
\[
 Z_-=\min\{10,I,W_\sigma-M_\sigma\}.
\]

\begin{proposition}\label{prop:r1lower}
The lower observation satisfies $-161\le Z_-\le10$ and $\mathbb E Z_-\le v$.
\end{proposition}
\begin{proof}
Every upward jump is at most one, so $M$ is at most 161 through $\sigma$. The unadjusted costs are nonnegative. For any admissible selection time $\tau$ of finite expected rank, optional sampling gives $\mathbb E M_{\tau\wedge\sigma}=0$. On $\{\tau\le\sigma\}$ use the inside or outside candidate for $\tau$. On $\{\tau>\sigma\}$ the conditional expected rank given the full past at $\sigma$ is at least $V(c_\sigma)$, hence at least $W_\sigma$. Subtracting the stopped martingale and taking expectations gives the claim after taking the infimum over rules. The weak inequality in the first event matters when a jump triggers $\sigma$. The algorithm records that arrival before ending the simulation.
\end{proof}

\subsection{The upper observation and its support}

Use the upper step schedule, starting from the empty history. At an inside arrival accept if
\[
 L(c_{u-},y)<\widehat V+h(y)\qquad\text{and}\qquad L(c_{u-},y)\le100 .
\]
Reject all other arrivals until a switch. At each step start and after each rejected inside point has entered the history, switch to the $b=2$ rule if $S(u)\ge100$, $M_u\le-15$ or $M_u\ge200$. Also switch at the first continuous crossing of either martingale boundary and in any case at $T$ if still active. The switch applies to future points on the whole strip. Let $\rho$ be the first acceptance or switch, and let $C_\rho$ be $L$ on direct acceptance and $A+S(\rho)$ on switching. Define
\[
 Z_+=C_\rho-M_\rho ,
\]
including the martingale jump at an accepted point. Run C does not clip this score.

\begin{proposition}\label{prop:r1upper}
The upper observation satisfies $-200\le Z_+\le244$ and $v\le\mathbb E Z_+$.
\end{proposition}
\begin{proof}
The rule is adapted to the inside process until $\rho$, and a switch gives exactly the conditional mean in \eqref{eq:r1S} plus $A$. Thus $\mathbb E C_\rho$ is the risk of an admissible policy. Optional sampling at $\rho\le T$ proves the expectation inequality.

To bound the support, observe that $-zk_2'(z)\le2k_2(z)$ and $H(u)\ge800e^{-5}>2$. The outside term in \eqref{eq:r1S} is $4(e^{2u}-e^u)/(3X)$, so between arrivals $S'\le2S+2$. A rejected arrival adds at most one. Each such segment starts below 100 while active and lasts at most $\delta=0.04$. The same differential bound applies to the midpoint projection of the step-start history. Hence both $S(\rho)$ on switching and $S_m^a$ on any active step are bounded by
\[
 100e^{2\delta}+(e^{2\delta}-1)+1
 \le S_*:=100e^{2\delta}+4(e^\delta-1)+1.5 .
\]
Here $e^\delta+1\le4$. Before the last jump the martingale is within its two safety boundaries, and a jump lies between $-(A+S_*+D)$ and one. Continuous crossings stop at the boundary itself. Therefore
\[
 -15-(A+S_*+D)\le M_\rho\le201,\qquad
 1\le C_\rho\le\max\{100,A+S_*\}.
\]
The lower endpoint follows. Even with the implementation's extra slack, the upper endpoint is
\[
 \left\lceil\max\{100,A+S_*\}+15+A+S_*+D+2+10^{-8}\right\rceil=244 .
\]
The recorded support uses $-200-10^{-8}$ for the lower endpoint. These small allowances do not constitute a proof of accumulated floating-point error bounds.
\end{proof}

The mathematical construction has no fixed storage limit. An implementation that aborts on a buffer overflow must treat that event as a failed run. Discarding paths or substituting arbitrary scores could invalidate the mean inequalities. The inference below requires the simulated scores to satisfy these inequalities and the stated supports under the sampling model.

\section{Inference for two expectations}\label{sec:test}

Write $\mu_-=\E Z_-$ and $\mu_+=\E Z_+$. We use the inequalities
$\mu_-\le v\le\mu_+$ proved above. A lower confidence bound for $\mu_-$ and an upper confidence bound for $\mu_+$ suffice. Neither score is assumed to have mean $v$.

\subsection{Predictable betting}
We use the betting approach of Waudby-Smith and Ramdas \cite{bet}. Orient both tests as lower tests. On the lower side put $s=1$, $Z=Z_-$, and on the upper side put $s=-1$, $Z=Z_+$. Write $Y_i=sZ_i$ for the oriented observations and $\theta=\E Y_i$. The lower support point $a$ and upper search limit $b$ are
\[
 (a,b)=(-161,2.31)\quad\text{or}\quad(-244,-2.30),
\]
respectively. For $m\in[a,b]$ put
\[
 K_N(m)=\prod_{i=1}^{N}\{1+\lambda_{j(i)}(Y_i-m)\},
\]
where $j(i)$ is the batch containing observation $i$. For each side $N$ is fixed before its run. For batch $j$ let $\widehat s_j^2$ be the sample variance of the pooled observations from strictly earlier batches. Use pilot standard deviations $0.025$ and $0.046$, respectively, for the first batch. The implemented rule is
\begin{equation}\label{eq:rates}
 \lambda_j=\min\left\{\frac{0.9}{b-a},
 \sqrt{\frac{2\log(1/\alpha)}{N\max(\widehat s_j^2,10^{-12})}}\right\},
 \qquad \alpha=10^{-4}.
\end{equation}

\begin{theorem}\label{thm:cover}
Condition on design information fixed before formal sampling. Suppose $Y_i\ge a$ almost surely and $\E(Y_i\mid\mathcal F_{i-1})=\theta$ within each stream, with $\mathcal F_{i-1}$ containing all information used to set the current stake. Assume the directional mean inequalities above. On each side return any $\ell\in[a,b]$ with $K_N(\ell)\ge1/\alpha$, or the support point $a$ if no rejection is used. Denote the two outputs by $\ell_-,\ell_+$. Then
\[
 \Prob\{\ell_-\le v\le-\ell_+\}\ \ge\ 1-2\alpha .
\]
\end{theorem}
\begin{proof}
For each realized sample the rates are independent of the candidate argument $m$. In exact arithmetic the factors are at least $0.1$ and are nonincreasing in $m$. The rounded caps in the files still satisfy $\lambda_j(b-a)<1$, which suffices for positivity. If $\theta>b$ the claimed one-sided coverage is automatic. Otherwise $K_i(\theta)$, defined by the first $i$ factors, is a nonnegative martingale starting at one, by predictability of the rates and the conditional mean assumption. On $\{\ell>\theta\}$, monotonicity implies $K_N(\theta)\ge K_N(\ell)\ge1/\alpha$. Markov's inequality bounds this event by $\alpha$. Apply the union bound to the two streams. Independence between streams is unnecessary.
\end{proof}

The implementation bisects to a bracket of width at most $10^{-7}$ with a log-wealth threshold $\log(10000)+10^{-6}$. It subtracts $10^{-9}$ from the rejected oriented candidate, rounds down to six decimals and recomputes log wealth there. This rounds the reported upper endpoint upward after undoing the sign. Testing the final candidate directly avoids relying on interpolation or on a grid of individually valid tests.

\subsection{Design history and multiplicity}
Each formal experiment used 40 batches per side. A and B used $256{,}000$ lower and $512{,}000$ upper paths per batch. C kept the lower count and doubled the upper count. The following distinctions matter for interpreting the first table.

\paragraph{Run A.}
An earlier frozen predictor gave scores with reported supports $[-80,10]$ and $[1.5,306.1576618006511]$. Its lower martingale cutoff was 80, with a jump at most one and unadjusted costs at least one. The upper score was raised to 1.5 whenever smaller, which preserves an upper bound in expectation. For independent identically distributed observations of range length $R_0$ and unbiased sample variance $S_N^2$, the empirical Bernstein half-width used on each side was \cite[Theorem~4]{eb}
\[
 \sqrt{2S_N^2\log(2/\alpha)/N}+
 \frac{7 R_0\log(2/\alpha)}{3(N-1)} .
\]
The archived batch means and variances give $2.30390335$ and $2.30986509$ before outward rounding.

\paragraph{Run B.}
The new predictor used for B was retained in C. B used supports $[-121,10]$ and $[1.5,111]$, and capped its stakes at $0.75$ divided by the full support length. It used the upper step schedule on both sides, lower cutoff 120, upper martingale boundaries $-15,40$, switch threshold 35 for $S$, and acceptance cost ceiling 50. The upper score again had a floor of 1.5. The lower cutoff had been selected from six alternatives using exploratory data. Formal estimation was on separate streams.

\paragraph{Run C.}
The final design uses Section~\ref{sec:r1scores}. It refines the lower steps, raises the lower cutoff and relaxes the upper safeguards while eliminating the upper score floor. Before formal evaluation, a validation sample of $1{,}048{,}576$ paths per side per design was used to project widths by resampling. At B's path counts the projected widths were $0.002025$ and $0.000786$. The ratio $0.388$ was below the continuation threshold $0.85$. With the larger upper sample the projected width was $0.000716$. The validation comparison determined whether to proceed. The formal observations alone enter the interval.

\paragraph{Which probability is controlled?}
The parameters and primary tests for B and C were recorded in local run manifests. The historical record for A specifies the one-sided error level and reports the empirical Bernstein endpoints. We make no claim of external preregistration. Under the respective score, sampling and implementation assumptions for all three runs, including validity conditional on earlier design choices when a new run is launched, the probability of any miss among the three reported procedures is at most $6\alpha=0.0006$. This follows by bounding each run's error on the event that it is launched, then adding. Their observed intersection is the interval from C. This simultaneous statement concerns these three procedures only. The narrower batch-$t$ diagnostics, exploratory estimates and version~1 are excluded. No guarantee conditional on passing a diagnostic, or on the observed nesting, is asserted.

\section{Results and computational checks}\label{sec:results}
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Run C & Lower score & Upper score\\
\midrule
Paths & $10{,}240{,}000$ & $40{,}960{,}000$\\
Sample mean & $2.306104867$ & $2.306581497$\\
Pooled standard error & $0.000007551$ & $0.000007321$\\
Between-batch standard error & $0.000006412$ & $0.000007488$\\
Reported endpoint & $2.305939$ & $2.306646$\\
Log wealth at endpoint & $9.26922827$ & $9.21467192$\\
Rational lower check, rounded down & $9.26918928$ & $9.21449187$\\
\bottomrule
\end{tabular}
\end{center}
The reported confidence interval for $v$ is therefore
\[
 \boxed{[2.305939,\ 2.306646]} .
\]
Its width $0.000707$ consists of the observed mean gap $0.00047663$ and outward offsets $0.00016587$ and $0.00006450$ (rounded). Sampling error affects both means. In particular, subtracting two upper bounds cannot give a lower bound on the regret of a policy. We make no such comparison. The standard errors describe variability and do not set the endpoints.

\subsection{Random streams and exceptions}
The simulator uses the 64-bit \texttt{xoshiro256**} generator. In zero-based batch $j$ and chunk $k$, $0\le j<40$ and $0\le k<256$, the C seeds are
\[
 \begin{array}{ll}
 \text{lower:}&150000000000+3000000j+10007k,\\
 \text{upper:}&152000000000+30000000j+104729k .
 \end{array}
\]
Each chunk generates $1000$ or $4000$ paths, respectively. The evaluation order is batch, chunk, then path. The 61,440 formal chunk seeds across A, B and C were distinct. Distinct integers cannot establish independence of pseudorandom streams.

The following exceptions qualify the separation between development and evaluation.
\begin{itemize}
\item Some software checks reused initial formal seeds, including the first 64 chunks in each of the first four batches on each side. Small configurations used $4\times256$ lower and $4\times512$ upper paths. The tests changed settings such as the observation window and switching thresholds. The development log describes implementation comparisons without using these outcomes to select parameters. In particular, shared upper streams cannot be dismissed on the basis of a change in the lower time step.
\item C was restarted with 32 chunks per scheduling group in place of four. The execution log records that no batch had finished and no score had been inspected. This retained the manifest and chunk seeds. The restart did not produce an additional formal interval.
\end{itemize}
The coverage interpretation requires that such development checks did not influence selection through information about formal outcomes. As a post hoc sensitivity check, we dropped the first 64 chunks of batches 0 through 3 on each side. With the original cap rates held fixed, the remaining $9{,}984{,}000$ and $39{,}936{,}000$ scores gave endpoints $2.305935$ and $2.306647$ (log wealth $9.23148$ and $9.25422$). We did not combine these with C or count this diagnostic as a fourth confidence guarantee.

\paragraph{Implementation checks.}
No path was dropped or clipped in C. The lower martingale means at $u=1,3$ and at the cutoff, in estimated standard-error units, were $-0.39,-1.91,2.29$. These passed the recorded absolute threshold of three. The upper stopped martingale mean was $-0.000162$ with standard error $0.000434$. The calculations use floating-point arithmetic and pseudorandom input. Theorem~\ref{thm:cover} applies to the simulated output under the stated conditional mean and support assumptions. The diagnostics do not prove those assumptions. In particular, this statistical calculation provides no deterministic enclosure for $v$.

\subsection{An arithmetic check without repeating the simulation}
The two observed betting rates were at their respective caps in every batch. This fact can be checked from the archived scores without treating rate selection as fixed in advance. For either sign put $D_0=2^{36}$ and $c_0=37/16$. For each recorded binary64 score $Z_i$ define the integer
\[
 q_i=\lfloor D_0s Z_i\rfloor-D_0s c_0 .
\]
In each batch group observations by $\lfloor 4q_i/D_0\rfloor$. Store the count, extrema and sums of $q_i$, $|q_i|$ and $q_i^2$ for each nonempty group. Since $0\le D_0s(Z_i-c_0)-q_i<1$, the sample variance over a prefix of $n>1$ observations is at most
\[
 \frac{\sum_i q_i^2+2\sum_i|q_i|+n}{D_0^2(n-1)} .
\]
This uses squared deviations about $c_0$ in place of those about the sample mean. Across the required prefixes, including the initial pilot variances, the bounds are below $0.000664393$ and $0.002253241$, respectively. They imply cap activation in \eqref{eq:rates}, even replacing $\log(10000)$ by 9. The recorded rates are also checked against the binary64 caps.

For a reported decimal endpoint $x$ on the original scale put
$z_i=\lambda_j(q_i/D_0+s(c_0-x))$. Each true log term for the stored observation is at least $\log(1+z_i)$. Within a group let $r=\max|z_i|<1$ and $z_*=\min z_i$. The power series through the cubic term gives
\[
 \log(1+z_i)\ \ge\
 z_i-z_i^2\left(\frac12-\frac{z_*}{3}+\frac{r^2}{4(1-r)}\right).
\]
Indeed $z_i^3\ge z_* z_i^2$ and the absolute remainder is at most $|z_i|^4/[4(1-r)]$. Thus the group sums suffice for a rational lower bound on log wealth using the actual stored rates. Both checks in the table exceed $9.2104+10^{-6}$, and the exponential series gives $9<\log(10000)<9.2104$. This verifies rejection for the supplied integer summaries. It does not bound simulation error incurred before a score is stored.

\paragraph{Replication.}
From the \texttt{anc/} directory, run \texttt{python check.py} with Python 3.10 or later to check the two bounds using the standard library. The checker reads \texttt{batches.json}, \texttt{parameters.json} and \texttt{summary.json}. The integer summaries and the per-batch SHA-256 digests were obtained from all 80 archived score arrays. Re-evaluating both tests on those arrays gave the log wealths above. The full path arrays are omitted.

With NumPy and Numba installed, \texttt{python replay.py} checks the first 16 scores on each side, using the frozen weights in \texttt{network.json} and the simulation routines in \texttt{v3\_core.py} and \texttt{v3\_features.py}. Run \texttt{python replay.py -{}-side lb -{}-batch 0} for one full lower batch, or \texttt{python replay.py -{}-full} for the computationally expensive regeneration of both streams, batch digest and moment comparisons, and inversion. The digest uses little-endian binary64 in path order. Differences in floating-point libraries can prevent bitwise replication. The supplied files target run C from a fixed model. They omit training, the historical runs A and B and development tests. The original version~1 software does not reproduce C.

\paragraph{Provenance.}
Version 1 credited Anthropic Claude Opus 5.5 for the research and Google Gemini 4 Neon for writing. Claude directed the later simulation study and ran the formal experiments, with OpenAI Codex contributing code and tests. OpenAI Codex prepared this revision, checked the archived score batches, and assembled the reproducibility files. Wentao Meng directed the revision and has checked and understood parts of the work. The mathematical arguments and numerical implementation have not been independently peer reviewed.

\end{document}